\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=25mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={When are pairwise bounds sharp for constant MIMO interference channels?},
 pdfauthor={Mack Grenfell},
 pdfsubject={Developed and written with OpenAI Codex under Mack Grenfell's direction. No human mathematical review or peer review.},
 pdfkeywords={MSC 2020 94A40, degrees of freedom, finite representation type, interference alignment},
 linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheoremstyle{article}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{article}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\topic}[1]{\par\medskip\noindent{\color{coal}\textbf{#1.}}\enspace}
\newcommand{\sect}[1]{\section{\texorpdfstring{\color{coal}#1}{#1}}}

\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\eps}{\varepsilon}
\newcommand{\cD}{\mathcal D}
\newcommand{\cP}{\mathcal P}
\newcommand{\cS}{\mathcal S}
\newcommand{\cT}{\mathcal T}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\rad}{\operatorname{rad}}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries When are pairwise bounds sharp for\\
constant MIMO interference channels?\par}
\vspace{9pt}
{\color{slate}Mack Grenfell\hfill 31 December 2026\par}
\vspace{15pt}
Two users joined by an invertible interference link share at most $m$ degrees of
freedom when every terminal has $m$ antennas. When do these pairwise constraints
describe the whole region? We give a criterion for fixed real channels whose
normalized interference algebras have finite representation type. It assigns
nonnegative weights to indecomposable modules and tests how much of each
module can reach a given real subspace at a receiver. The criterion uses the
finite-entropy formula of Grenfell \cite[Theorem~1]{G} as a preprint input.\par
\endgroup

\sect{The pairwise region}
There are $K$ independent transmitter--receiver pairs. In each use of the
memoryless channel the receivers observe
\[
             Y_i=\sum_{j=1}^K A_{ij} X_j+Z_i,\qquad X_j,Y_i\in V=\R^m .
\]
The matrices are constant and known to all terminals. The noises are independent
standard Gaussians. Each receiver wants its own message. There is no cooperation
or feedback. Use average error and average squared norm at most $P$ per use at
each transmitter. Write $\cD$ for the limiting capacity region after division by
$\tfrac12\log_2 P$ as $P\to\infty$. The limit is in Hausdorff distance \cite{G}.

Assume each $A_{ij}$ with $i\ne j$ is zero or invertible. Put
\[
 \cP=\{d\in[0,m]^K : d_i+d_j\le m\ \text{if } i\ne j,\ A_{ij}\ne0\}.
\]
\begin{theorem}[Pairwise region]\label{whole}
Suppose all direct matrices are invertible and the interference algebras
satisfy the finite representation type hypothesis of Section~\ref{test}. Then
$\cD=\cP$ if and only if the weights in \eqref{mass}--\eqref{budget} exist
for $d_i=m/2$ at every user.
\end{theorem}
\noindent The test allows arbitrary missing cross links. It also applies to singular
direct matrices for the narrower question of attaining a specified tuple with
equality on every interference edge. The list of possible integer dimensions
in the test is finite. We give no procedure to find all realizable lists for
arbitrary real data.

The weights have two roles. In the converse, they record how much entropy
remains when independent copies of a transmitter's input are observed
through systems of linear relations. In the construction, they specify how
many message coordinates to allocate to each module. The same subspace
inequality controls both steps.

For semisimple algebras the test reduces to ranks of idempotents. A
three-user example with two antennas shows what this reduction can miss
when the algebra contains a nonzero nilpotent ideal. The idempotent
inequalities pass, yet the sum is at most $14/5$ instead of the pairwise
maximum of three.

\newpage
\sect{The module test}\label{test}
Use a bipartite graph with row vertices $R_i$, column vertices $C_j$ and
edges $R_iC_j$ for $i\ne j$ with $A_{ij}\ne0$. Multiply block rows on the left
and block columns on the right by invertible real matrices to make all gains
on a spanning forest identities. Starting at each root, solve successively for
the next multiplier. Write $g_{ij}$ for the normalized cross gains and $D_i$
for the normalized direct gains.

These changes preserve $\cD$. Indeed invertible coordinate changes give input
ellipsoids and positive definite noise covariances. Bound the ellipsoids between
balls and the covariances above and below by scalar multiples of the identity.
Adding independent noise degrades each marginal channel. Rescaling to unit
noise thus bounds the region between the original regions at two constant
multiples of $P$, with identical normalized limits.

Fix $d\in\cP$ with equality on every edge. Each component $B$ has one value
$h_B$, equal to $d_j$ at a column $C_j$ and $m-d_i$ at a row $R_i$. This
includes isolated vertices. Write $B_i$ and $C_i^*$ for the components of
$R_i$ and $C_i$ respectively. In particular $h_{B_i}+h_{C_i^*}=m$.

\topic{Algebra hypothesis}
Let $A_B\subseteq M_m(\R)$ be the unital rational algebra generated by the
gains on $B$, closed under inverses of elements invertible on $V$. One may
also include the projections of Section~\ref{admit} in this closure. Assume
$A_B$ is a finite product of algebras each finite-dimensional over a central
field and of finite representation type. Thus each factor has only finitely
many isomorphism classes of nonzero indecomposable finite-dimensional left
modules. List one $T$ per class, with other factors acting by zero. Write $F_T$
for its factor's field and $a_T=\dim_{F_T}T$. The field need not act by real
scalar matrices. A tree or isolated vertex has algebra $\Q I$.

\topic{Receiver test}
Group the arguments of $L_i=[I\ \ D_i]$ by their components $B_i,C_i^*$.
For a participating $B$ let $L_{iB}$ be the corresponding block, with $p_B$
arguments. If the components agree there is one block with $p_B=2$.
Otherwise each has $p_B=1$. For real $U\le V$ set
\[
 K_{iT}(U)=\{z\in T^{p_B}: L_{iB} f^{[p_B]}(z)\in U
                 \text{ for every } f\in\Hom_{A_B}(T,V)\}.
\]
The same $f$ acts on every argument. Precomposition with scalar multiplication
on $T$ gives $F_T$-linearity of this subspace. The maps $f$ respect the whole component
algebra. Their space is real and finite-dimensional, since the images of
finitely many module generators determine each map.

\begin{theorem}[Edge equalities]\label{main}
Under the algebra hypothesis, with arbitrary direct matrices, $d\in\cD$
if and only if there are real $c_T\ge0$ such that
\begin{align}
 \sum_{T\text{ in }B} c_T a_T &= h_B &&\text{for each component } B, \label{mass}\\
 \sum_{B\text{ at }i}\ \sum_{T\text{ in }B} c_T\dim_{F_T}K_{iT}(U)
 &\le \dim_\R U &&\text{for every }i,\ U\le V. \label{budget}
\end{align}
\end{theorem}

\newpage
\sect{The entropy input and the half point}\label{finite}
For independent finite-support inputs $X_j\in V$ in normalized coordinates, put
\[
 S_i=\sum_{j\ne i}g_{ij}X_j,\qquad O_i=S_i+D_iX_i,\qquad
 N=\max_{i,\ell} H((O_i)_\ell).
\]
All entropies are discrete, in bits. Our input from the preprint
\cite[Theorem~1]{G} is the finite-entropy formula
\begin{equation}\label{formula}
 \cD=\overline{\{0\}\cup\bigcup_{N>0}\prod_i[0,s_i]},
 \qquad s_i=\frac{H(O_i)-H(S_i)}{N}.
\end{equation}
Here the union runs over the indicated input laws. The numerator is
$I(X_i;O_i)$, so $s_i N\le H(X_i)$. On an edge $R_iC_j$, independence
and invertibility give $H(S_i)\ge H(X_j)$. Since $H(O_i)\le mN$ this proves
$\cD\subseteq\cP$.

\begin{proof}[Proof of Theorem~\ref{whole} assuming Theorem~\ref{main}]
The half point belongs to $\cP$. Conversely suppose it belongs to $\cD$.
Each vertex of $\cP$ has entries in $\{0,m/2,m\}$. Indeed take the undirected
graph of tight pairs among the entries strictly between $0$ and $m$. No such entry has
a tight pair with an endpoint value. On a bipartite component, including a
singleton, small alternating perturbations of either sign preserve feasibility.
This contradicts extremality. An odd cycle forces all values in its component
to equal $m/2$.

Keep only the users assigned $m/2$ at a given vertex. Silencing others
preserves the half rates, since adding back independent interference degrades
each remaining observation and cannot decrease any scalar entropy in
\eqref{formula}. Users assigned $m$ have only zero neighbours. They can
operate simultaneously on their invertible direct channels at $m$ degrees
of freedom each. Time sharing gives the polytope.
\end{proof}
For a fully connected network with $K\ge3$, attaining sum $Km/2$ is
equivalent to attaining the half point. Equality in the sum of all pair
bounds forces equality in each one.

\topic{Prior work}
Zamanighomi and Wang \cite[Corollary~2]{ZW} give this pairwise region for
almost all fully connected equal-antenna channels. Stotz and B\"olcskei give
a vector information-dimension formula for the sum almost everywhere and
for rational matrices \cite[Theorems~3--4]{SBV}, and a scalar entropy formula
with converse almost everywhere and for algebraic cross coefficients
\cite[Theorem~3]{SBE}. Their addendum to \cite{SBV}, \S III.E,
Proposition~1, rules out the half point for fully connected rational
three-user parallel channels when the first direct gain in their standard
form is constant across subchannels. For scalar channels, G\"ul et al.\ \cite[Theorem~1]{Gul}
give a scaled injectivity condition sufficient for all matrices and necessary
almost everywhere. Grenfell \cite[Theorem~5]{G} gives the scalar half-point
criterion for every topology. Here the fixed matrix gains can fail to commute.
Our test concerns exact coefficients under the algebra hypothesis.

\topic{How the test is used}
For each receiver record the integers $\dim U$ and
$\dim_{F_T}K_{iT}(U)$ jointly as $U$ varies. The latter lie between zero
and $p_B a_T$. Once the realizable lists are known, the remaining problem
is linear feasibility in the weights, with the same weights at all receivers.
Even $U=0$ can matter. A nonzero tuple sent to zero by every allowed map
forces the weight of its type to vanish. Section~\ref{simple} reduces the
test to idempotents for semisimple algebras. Section~\ref{example} shows
why more modules can be needed.

\newpage
\sect{Entropy at a tight edge}\label{admit}
For necessity, take experiments in \eqref{formula} with $s_i\ge d_i-o(1)$.
Errors $o(N)$ are relative to $N$ along this sequence, even if $N$ stays
bounded or tends to zero. If $d=0$ there are no edges and \eqref{mass}--\eqref{budget}
hold with weight $m$ on each isolated row and zero on each column.
Otherwise the experiments exist with $N>0$. On an edge $R_iC_j$,
\[
 (d_j-o(1))N\le H(X_j)\le H(S_i)\le(m-d_i+o(1))N .
\]
Thus each incident column has entropy $h_B N+o(N)$ and every nonempty
row has $H(S_i)=h_{B_i}N+o(N)$ and $H(O_i)=mN+o(N)$. For any real
linear $P$ on the output of such a row,
\begin{equation}\label{project}
 H(PO_i)\ge(\rk P)N-o(N).
\end{equation}
Indeed $m-\rk P$ original coordinates complete $P$ to an injection.

\topic{Comparing inputs}
In a component with at least two columns write $h=h_B$.
Among laws of entropy $hN+o(N)$ write $X\sim Y$ when $H(X-Y)=hN+o(N)$,
always taking independent representatives. As in \cite[Section~9]{G},
\[
 H(X-Z)+H(Y)\le H(X-Y,Y-Z)\le H(X-Y)+H(Y-Z).
\]
Keep $X-Z$ and condition the remaining difference further on $X,Z$. This
gives transitivity. Symmetry then gives self-equivalence of any related law.
For independent copies $X_1,X_2,Z$ of a self-equivalent law,
\[
 H(X_1+X_2)\le H(X_1-Z+X_2)\le 2H(X_1-Z)-H(Z).
\]
The last step uses data processing for the information about $X_2$.
Hence $X\sim -X$. Two columns meeting at a tree row along tree edges have
$X\sim -Y$ by the row bound, so $X\sim Y$. Tree paths relate all columns to
one reference law $X$. Every non-tree edge shares its row with a tree edge. Comparing
those two terms and using invariance under common invertible maps gives
$X\sim gX$ for every gain $g$ in the component.

\topic{Replacing a sum}
For independent $X,Y,W$ and a real linear $L$,
\begin{equation}\label{dp}
 0\le H(LX+LY+W)-H(LX+W)\le H(X+Y)-H(X).
\end{equation}
The middle difference is information about $Y$, obtained by processing
$X+Y$ through $L$ and adding independent noise $W$. For equivalent inputs
$X,Y$ we have $H(X+Y)=hN+o(N)$ by the sign rule above. Applying
\eqref{dp} in both orders compares $H(LX+W)$ and $H(LY+W)$ up to $o(N)$
through the common sum $LX+LY+W$. A row's entire interference can be replaced by a
single independent reference copy, even after projection and addition of
independent terms. Keep one tree input first, since all other terms together
increase its entropy by only $o(N)$ before projection. In a component with
one column each nonempty row already sees just that input with gain $I$.

\newpage
\topic{Closure under matrix operations}
Call a matrix $a$ admissible if
$H(X+aY)=H(X)+o(N)$ for independent copies of the reference law in a
component with at least two columns. This holds for $0,\pm I$ and all edge
gains. For admissible $a,b$ and independent copies $X_1,X_2,Y$,
\[
 I(Y;X_1+aY,X_2+bY)
 \le H(X_1+aY)+H(X_2+bY)-2H(X)=o(N).
\]
Adding the observations gives entropy at most $H(X_1+X_2)+o(N)$.
Dropping the independent $X_2$ proves admissibility of $a+b$. For products,
with $X,Y,Z$ independent copies, data processing for $Z$ gives
\[
 H(X+abZ)\le H(X+aY+abZ)
       \le H(X+aY)+H(Y+bZ)-H(Y).
\]
For invertible $a$, apply $a^{-1}$ and exchange the copies. This proves closure under inverses and
the rational algebra operations, since it gives $(k I)^{-1}$ for every
nonzero integer $k$.

For an admissible $a$ one may also adjoin the projection onto $\im a^m$
along $\ker a^m$. In these coordinates write $X=(Y,Z)$ and let $b$ be the
invertible restriction of $a^m$ to its image. With an independent copy $X'$,
\[
 H(X)+o(N)=H(X+a^mX')=H(Z)+H(Y+bY'\mid Z)\ge H(Z)+H(Y).
\]
Conditioning further on $Y$ gives the last inequality. By \eqref{dp},
$H(Y+Y')\le H(Y)+o(N)$. Thus $H(Y+Y',Z)\le H(X)+o(N)$, proving the
projection admissible. We may iterate these operations.

For any fixed $p\times q$ matrix $M$ over $A=A_B$ this yields
\begin{equation}\label{mask}
 H(X^{[p]}+M\widetilde X^{[q]})=pH(X)+o(N),
\end{equation}
where brackets denote independent copies and the tuples are independent.
For each row, bound each successive increment by its separate increment
using \eqref{dp}. Sum over rows and condition on the second tuple for the
reverse bound.

\sect{How entropy gives module weights}\label{weights}
Continue with this $A$. All modules below are finite-dimensional on each
factor over its specified field. They have finite presentations since each
factor is finite-dimensional over that field. For a left module $W$ on $q$
generators write the relations as rows of a matrix $R$ over $A$, with
coefficients acting on the left. Thus $\Hom_A(W,T)$ consists of the
assignments $z\in T^q$ with $Rz=0$. Define
\begin{equation}\label{value}
 \lambda(W)=\lim\frac{H(X^{[q]}\mid R X^{[q]})}{N}.
\end{equation}
Take one subsequence for all components and all such matrices. There are
countably many, since the algebra closures use finite expressions in finitely
many generators. The ratios are bounded for each $q$.

\newpage
\begin{lemma}\label{char}
The value $\lambda$ is independent of presentation, additive on direct
sums and satisfies $\lambda(A)=h_B$. For an exact sequence
$W\to Y\to Z\to0$ one has
\begin{equation}\label{exact}
 0\le \lambda(Y)-\lambda(Z)\le\lambda(W).
\end{equation}
\end{lemma}
\begin{proof}
Redundant relations leave the conditioning unchanged. On adding a generator
with definition $y=gx$, put $x=X^{[q]}$ and take an independent copy $y$
of $X$. The change in the numerator is $H(X)-H(y-gx\mid Rx)=o(N)$,
by \eqref{mask} and by conditioning further on $x$. Two presentations can
be extended to the union of their generator lists by such definitions.
On common generators the relation rows span the same left submodule.
Block diagonal presentations give additivity, and a single free generator
gives the value at $A$.

Present $Y$ by $R$ on $q$ generators, put $x=X^{[q]}$, and express the
images of generators of $W$ by rows of $G$ in those generators of $Y$. Then $Z$ has the additional relations $G$,
so the difference in \eqref{exact} is the limit of $H(Gx\mid Rx)/N$.
If $P$ presents $W$, then $PG=DR$ for a matrix $D$ over $A$. Let $x'$
be an independent reference tuple with one copy per generator of $W$ and
put $y'=Gx+x'$. We have
\[
 \begin{aligned}
 H(Gx\mid Rx)&\le H(y'\mid Rx,Px')\\
 &= H(y'\mid Rx)-H(Px')\le H(x')+o(N)-H(Px').
 \end{aligned}
\]
For the first inequality condition further on $x'$. For the equality,
$Px'$ is independent of $Rx$ and recovered from $(y',Rx)$ because
$Py'=DRx+Px'$. The last step uses \eqref{mask}.
Divide by $N$ and pass to the limit.
\end{proof}

\topic{Decomposition}
Additivity and the upper bound in \eqref{exact} are the axioms of
Crawley-Boevey's characters, here with real values
\cite[Definition~3.1]{Krause}. We give the finite-type argument explicitly.
List the indecomposables $T_j$ and put $F_j=F_{T_j}$,
\[
             b_j(W)=\dim_{F_j}\Hom_A(W,T_j).
\]
For each $i$ form a map $g_i:T_i\to Y_i'$ with one component for every
basis vector of $\Hom_A(T_i,T_j)$ for $j\ne i$, and every basis vector of
the nonunit ideal of $\End_A(T_i)$ for $j=i$. Use separate copies of the
targets, with bases over the factor field. Maps across factors vanish.
Put $Z_i'=\coker g_i$.

To justify the ideal assertion, the eventual kernel and image decomposition
on an indecomposable makes each endomorphism either invertible or nilpotent.
A nonunit remains a nonunit upon multiplication on either side, by finite
dimensionality. If two nonunits summed to a unit, multiplying by its inverse
would express $1$ as the sum of two nonunits. Subtracting a nilpotent from
$1$ gives a unit, a contradiction.

\newpage
Restriction along $g_i$ from $\Hom_A(Y_i',T_j)$ has kernel
$\Hom_A(Z_i',T_j)$. Its image is all of $\Hom_A(T_i,T_j)$ for $j\ne i$
and precisely the nonunit ideal for $j=i$. Indeed an invertible composite
through a different indecomposable would split off $T_i$ there. Thus, with
$r_i=\dim_{F_i}(\End_A(T_i)/\rad\End_A(T_i))>0$,
\[
 b_j(T_i)-b_j(Y_i')+b_j(Z_i')=\mathbf 1_{i=j}\,r_i.
\]
The $b_j$ are independent. They span the real space of additive functions
since every module is a finite sum of indecomposables by induction on length.
Indeed evaluation on the list of indecomposables is therefore injective on
this space, whose dimension cannot exceed the size of the list.
Consequently
\begin{equation}\label{expand}
 \lambda(W)=\sum_j c_{T_j}b_j(W),\qquad
 c_{T_i}=\frac{\lambda(T_i)-\lambda(Y_i')+\lambda(Z_i')}{r_i}\ge0
\end{equation}
by Lemma~\ref{char}. Evaluation at $A$ gives \eqref{mass}. In components
with at most one column simply put weight $h_B$ on the sole type $\Q$.

\sect{The dimension bound at a receiver}\label{necessity}
Fix $i$, $U\le V$ and a quotient map $P$ with kernel $U$. For each participating
component put
\[
        k_B=\sum_{T\text{ in }B} c_T\dim_{F_T}K_{iT}(U),\qquad p=p_B .
\]
First suppose $B$ has at least two columns. For each $T$ take a basis of
$K_{iT}(U)$ over $F_T$. Use one copy of $T$ per basis vector and let $W$
be their direct sum. Assemble the basis vectors as a single tuple
$z=(z_1,\ldots,z_p)\in W^p$, with the specified basis vector in its own
summand. Choose a presentation $R$ for $W$ and rows $G$ representing
the elements of $z$. We claim that
\begin{equation}\label{evaluation}
 \lambda(W)-\lambda(W/\textstyle\sum_\ell Az_\ell)=k_B.
\end{equation}
Indeed the corresponding difference for $b_j$ is the dimension of the
image of $\Hom_A(W,T_j)$ under evaluation at $z$. Composing with any
$T_j\to V$ shows that the image lies in $K_{iT_j}(U)$, by summing over
the copies. Projections to the chosen copies of $T_j$ give its whole basis.
Now apply \eqref{expand}.

For a fresh tuple $x=X^{[q]}$ of reference copies, set $Y_B=Gx$,
$Q_B=Rx$ and take an independent tuple $Z_B=X^{[p]}$. Adding the
relations $G$ in \eqref{value} gives
\[
 H(Y_B\mid Q_B)/N\longrightarrow k_B,\qquad
 H(Z_B+Y_B)\le p h_B N+o(N).
\]
The second bound is \eqref{mask}. Also $PL_{iB}Y_B$ is determined by $Q_B$.
Every assignment in $\ker R$ defines a module map $W\to V$. Thus
$PL_{iB}G$ vanishes on $\ker R$ and factors through $R$ as a real linear
map. Only the matrices over $A$ in \eqref{value} need a common subsequence.
The choice of the real quotient $P$ here is arbitrary.

\newpage
\topic{One column}
A component with exactly one column has $p_B=1$ whenever
it participates, since a user's own row and column are never adjacent.
Its reference input $X$ has entropy $h_BN+o(N)$ unless the column is
isolated, a case treated separately below. A map $\Q\to V$ may send $1$
anywhere. Thus $k_B=h_B$ if $PL_{iB}=0$, and $k_B=0$ otherwise.
For a nonisolated column use constant $Q_B$ and choose
\[
 (Y_B,Z_B)=
 \begin{cases}
 (X,0)&\text{if } PL_{iB}=0,\\
 (0,X)&\text{otherwise}.
 \end{cases}
\]
The preceding two entropy estimates and the determination by $Q_B$
still hold. In particular $PL_{iB}Z_B$ has the reference observation law
even in the first case. No doubling estimate is needed for this column.

\topic{Combining the components}
Take independent triples $(Y_B,Q_B,Z_B)$ for
the nonisolated components at $i$. Concatenate them as $Y,Q,Z$, with
$L$ the corresponding block map. Then $Z$ is independent of $(Y,Q)$
and $Q$ determines $PLY$. It follows that
\[
 \begin{aligned}
 H(Y\mid Q)&\le H(Z+Y\mid Q,PLZ)\\
 &=H(Z+Y\mid Q)-H(PLZ)\\
 &\le \sum_B p_B h_B N-H(PLZ)+o(N).
 \end{aligned}
\]
For the inequality in the first line condition further on $Z$. For the equality,
recover $PLZ$ from $Q,Z+Y$. The left side divided by $N$ tends to $\sum_B k_B$.

If both vertices are nonisolated, take all participating components.
By Section~\ref{admit}, $H(PLZ)=H(PO_i)+o(N)$, also when both reference
copies come from one component. Since $\sum_B p_B h_B=m$, \eqref{project}
gives $\sum_B k_B\le\dim U$.

\topic{Isolated column}
Suppose the row is nonempty but the user's column is
isolated. Apply the bound just proved using the row component alone, so
$H(PLZ)=H(PS_i)+o(N)$. By data processing,
\[
 H(PO_i)-H(PS_i)\le I(X_i;O_i)=d_iN+o(N).
\]
When $PD_i=0$ the left side vanishes. The isolated column contributes
$d_i$ precisely in this case and zero otherwise. Using \eqref{project} and
$h_{B_i}=m-d_i$ gives \eqref{budget} in both cases.

\topic{Isolated row}
At $U=V$ the test is automatic. Otherwise the row contributes
zero. For a nonisolated column apply the bound to that column alone, with
$H(PLZ)=H(PD_i X_i)+o(N)$. Since $O_i=D_i X_i$, its entropy is at least
$d_iN-o(N)$, and complementing $P$ by original coordinates loses at most
$(\dim U)N$. This gives $k_{C_i^*}\le\dim U$. If both vertices are isolated,
the only requirement is $d_i\le\rk D_i$, since the column contributes only
when $\im D_i\subseteq U$. A maximal independent set of rows of $D_i$
determines $O_i$, proving this last bound and completing necessity.

\newpage
\sect{A rank estimate for simultaneous constructions}\label{ranklemma}
We need a bounded error version of the connection between shrunk subspaces
and ranks of block matrices in noncommutative rank theory. See Ivanyos,
Qiao and Subrahmanyam \cite[Sections~1 and 2]{IQS} for context. We include
the argument to specify the field, the quantifier in $n$ and the use of shared
parameters.

\begin{lemma}\label{stack}
Let $\cS$ be a space of linear maps $\Q^a\to\Q^b$ over $\Q$. Denote the
span of $\{Sx:S\in\cS,\, x\in J\}$ by $\cS(J)$. Suppose
\[
                 \dim_\Q\cS(J)\ge\dim_\Q J\quad (J\le\Q^a).
\]
Then for each $n\ge1$ some $n\times n$ block array with entries in $\cS$
has kernel dimension at most $a^2$. For finitely many such families given
by linear functions of a common list of rational parameters, one array of
parameter choices works simultaneously, with the corresponding bound
for each family.
\end{lemma}
\begin{proof}
The condition persists over $\C$. Indeed the defect
$\dim J-\dim\cS(J)$ over $\C$ has a unique largest maximizing subspace.
Sums of maximizers are maximizers by the dimension formula, since
$\cS(J\cap J')\subseteq\cS(J)\cap\cS(J')$ and images of sums add.
Every automorphism of $\C$ over $\Q$ fixes this largest maximizer, so its
unique reduced row echelon basis is rational. To see why the fixed field
is $\Q$, recall that a nonrational algebraic element has a distinct conjugate, and a transcendental
element can be included in a transcendence basis and moved by translation.
In either case extend the field isomorphism to the algebraic closure, using
a common transcendence basis over the algebraic numbers in the first case.
Thus a positive defect would already occur over $\Q$.

Use $M$ independent indeterminates for the array parameters, a separate list
per block, realized by algebraically independent complex numbers. If the
kernel has dimension $k$, form a vector $x$ in a kernel basis over the
parameter field, with $k$ new algebraically independent coefficients.
The joint transcendence degree of the parameters and $x$ is $M+k$, since
the coefficients can be recovered from them.

Write $x=(x_1,\ldots,x_n)$ with $x_j\in\C^a$, and let $e$ be the
dimension of $J=\operatorname{span}_{\C}\{x_1,\ldots,x_n\}$. The coordinates of $x$ have transcendence degree at most $ae+ne$
by specifying a basis and expansion coefficients. Over the field generated
by these coordinates the kernel equations impose at least $ne$ independent
linear conditions on the parameters. Indeed each block row has separate
parameters. On $x$ its values as those parameters vary fill
\[
       \sum_{j=1}^n\{S x_j:S\in\cS_{\C}\}=\cS_{\C}(J),
\]
of dimension at least $e$. Ranks agree under field extension. Hence
\[
 M+k\le ae+ne+(M-ne),\qquad k\le ae\le a^2 .
\]
For each family the required rank is witnessed by a nonzero minor polynomial
(use $1$ for a vacuous bound). Their product is nonzero in the common
parameters and has a nonzero evaluation over the infinite field $\Q$.
\end{proof}

\newpage
\sect{Constructing finite inputs}\label{build}
Suppose \eqref{mass}--\eqref{budget} hold. Only a finite list of modules
is needed in each component for this direction. They can be any
finite-dimensional modules of the factors, extended by zero. We use neither
indecomposability nor finite representation type here.

\topic{Coefficient spaces}
Fix $\eps>0$ and a basis over $F_T$ in each $T$. Take a
nonzero finite-dimensional rational space $E_T\subseteq F_T$ and an
enlargement $E_T^+$ containing $E_T$ and its multiples by every matrix
entry of the actions of the component's cross gains in that basis, with
\[
 t_T=\dim_\Q E_T,\qquad \dim_\Q E_T^+\le (1+\eps)t_T .
\]
Indeed rational spans of monomials of degree at most $j$ in a finite list
of commuting elements grow at most polynomially in $j$. At some consecutive
degrees the dimension ratio is at most $1+\eps$. Include the constant
monomial. Write $\cT_T\subset T$ for the space of vectors with coordinates
in $E_T$ and $\cT_T^+$ for its enlargement.

Choose a real basis $(f_{T,b})_b$ of $\Hom_{A_B}(T,V)$. For a slot of
type $T$ the transmitted vector for $z\in\cT_T$ is
\begin{equation}\label{seed}
                  \sum_b w_b f_{T,b}(z).
\end{equation}
Take each $w_b$ freely in one rational space $W_0\subset\R$ of dimension
$L_0$. Choose $W_0^+\supseteq W_0$ of dimension at most $(1+\eps)L_0$
containing the products of $W_0$ by every scalar coordinate of $f_{T,b}(z)$,
$g_{ij} f_{T,b}(z)$ and $D_i f_{T,b}(z)$ for the relevant gains and
rational basis vectors $z$ of $\cT_T$. Apply the monomial argument in $\R$
to this finite list. We may make $L_0$ arbitrarily large by taking direct
sums of scaled copies of the two spaces, using multipliers independent
over the countable field generated by the list and the original bases.

Use
\[
 b_T=\lfloor L_0 c_T/t_T\rfloor,\qquad
 M_B=\bigoplus_{T\text{ in }B}\cT_T^{\,b_T},\qquad q_B=\dim_\Q M_B .
\]
Then $L_0 h_B-\sum_T a_T t_T\le q_B\le L_0 h_B$. Add the vectors
\eqref{seed} over slots to obtain a map $\Phi_B:M_B\to V$. Coefficients
are independent parameters across slots and components. Every transmitter
in $B$ uses the same map on its own message.

\topic{Two formal messages}
At receiver $i$ consider all maps
\[
 (x,y)\longmapsto \Phi_{B_i}(x)+D_i\Phi_{C_i^*}(y)
             \quad\text{into }(W_0^+)^m .
\]
Use two separate messages even if the maps coincide, and include a formal
reference message $x$ even at an empty row. The maps depend linearly
over $\Q$ on the coordinates of the coefficients in a basis of $W_0$.

\newpage
\topic{Verifying the rank hypothesis}
Let $J$ be a rational subspace of the
two-message domain. For each participating component, group corresponding
slots across its $p_B$ appearances. Take $U$ to be the real span of all vectors
\[
           L_{iB} f_{T,b}^{[p_B]}(z)
\]
as $z$ runs over the projections of $J$ to these grouped slots, and $B,T,b$
vary. Every such projection lies in $K_{iT}(U)$ by linearity in $f$. An
$F_T$-subspace of dimension $k$ meets the coordinate box over $E_T$ in
rational dimension at most $kt_T$, since some $k$ coordinates give an
injection on that subspace. Summing over slots gives
\[
 \dim_\Q J\le\sum_{B,T}b_T t_T\dim_{F_T}K_{iT}(U)
         \le L_0\dim_\R U .
\]
Conversely the rational span of all images of $J$ contains $W_0$ times
each of the displayed vectors. Activate only the corresponding coefficient
in its slot. Select a real basis of $U$ from those vectors. Its copies of
$W_0$ are independent over $\Q$, proving the hypothesis of Lemma~\ref{stack}.

\topic{Stacking}
Use the lemma for all receivers with one $n\times n$ array of
coefficient lists. It defines maps $M_B^n\to V^n$ by block multiplication.
Put $B=B_i$, $C=C_i^*$. The sum of the reference and desired images has
rational dimension at least $n(q_B+q_C)-(q_B+q_C)^2$. Enlarge the reference
domain by replacing $\cT_T$ by $\cT_T^+$ in every slot. Its image now
has dimension at most $(1+\eps)nq_B$ and contains all actual interference,
since each $f_{T,b}$ intertwines the gain action and the real coefficients
commute with the gains. Thus the dimension gained by adding the desired
image to the actual interference is at least
\begin{equation}\label{inc}
               n q_C-(q_B+q_C)^2-\eps n q_B .
\end{equation}
Indeed dimension gain only decreases when the interfering space grows.
This also covers the zero interference space.

\topic{One use and finite alphabets}
Combine the $n$ outputs by a common real
linear combination applied at each transmitter. Take its coefficients
independent over the countable field generated by the entries of bases of
the finitely many image spaces and the channel coefficients. This preserves
all relevant rational ranks. Each actual scalar output has rational rank
at most $n(1+\eps)L_0$.

Use independent uniform integer boxes of side $M$ in rational bases of
the stacked messages. An image of rational rank $r$ has entropy
$r\log_2 M+O(1)$. Condition on all but $r$ independent columns for the
lower bound. For the upper bound clear fixed denominators in an image
basis, leaving $O(M)$ choices per coordinate. Apply this to totals and
interferences in \eqref{formula}. For all $d_i>0$ take $\eps$ small, then $L_0$ and $n$
large enough that \eqref{inc} is positive. In the closure, letting $M\to\infty$
and then $n\to\infty$ gives simultaneous lower bounds
$(q_C-\eps q_B)/((1+\eps)L_0)$. As $L_0\to\infty$ at fixed $\eps$, the
rounding losses divided by $L_0$ vanish. Letting $\eps\downarrow0$ gives
$h_C=d_i$. Zero targets need no estimate. This proves Theorem~\ref{main}.

\newpage
\sect{When idempotents suffice}\label{simple}
Suppose each component algebra is a product
$A_B=\prod_s M_{\ell_s}(\Delta_s)$, where the division ring $\Delta_s$
has finite dimension $\delta_s$ over its centre $F_s$. Indices $s$ are
local to $B$. Use weights $w_{Bs}\ge0$ and define, for an idempotent
$E\in M_p(A_B)$,
\[
 \sum_s \ell_s w_{Bs}=h_B,\qquad
 \tau_B(E)=\sum_s w_{Bs}\rk_{\Delta_s} E_s .
\]
The rank on the right is the dimension of the right column space in
$\Delta_s^{p\ell_s}$. Unmarked ranks below are real ranks in the given
action on $V$.

\begin{corollary}\label{idempotents}
For an edge-saturating tuple the test is equivalent to the existence of
these weights with the following inequalities at every $i$, writing
$B=B_i$ and $C=C_i^*$.
\begin{align*}
 B=C:\quad &\rk([I\ \ D_i]E)\ge\tau_B(E)
      &&(E\in M_2(A_B)),\\
 B\ne C:\quad &\rk[E\ \ D_iG]\ge\tau_B(E)+\tau_C(G)
      &&(E\in A_B,\ G\in A_C).
\end{align*}
All variables $E,G$ in these tests range over idempotents.
\end{corollary}
\begin{proof}
The unique indecomposable for a factor is the column $T_s=\Delta_s^{\ell_s}$.
Indeed matrix units identify the diagonal parts of a module, and a left
$\Delta_s$-basis of its first part gives a decomposition into columns.
Set $w_{Bs}=\delta_s c_{T_s}$, giving exactly the displayed mass condition.

The space $K_{iT_s}(U)$ is a right $\Delta_s$-space by precomposition with
right multiplications. Given a block idempotent $E$, let $U$ contain its
received image $\im(L_{iB}E)$. Then $\im E_s\subseteq K_{iT_s}(U)$,
since applying $f$ on all coordinates commutes with $E$. Taking $U$ to
be the sum of the received images over the participating components,
\eqref{budget} proves the stated rank tests.

Conversely, for fixed $U$ take $E_s$ projecting onto $K_{iT_s}(U)$ over
$\Delta_s$ in each factor and assemble the component idempotents.
Then $\im(L_{iB}E)\subseteq U$. Indeed $V$ is the sum of the images
of the maps $T_s\to V$ by the same matrix unit argument, now allowing
infinite bases. For $V^{p_B}$ one can use those same maps coordinatewise,
putting zeros in unused coordinates. Applying $E$ first on the corresponding
tuples gives the required inclusion by the definition of $K_{iT_s}(U)$.
The rank tests now give \eqref{budget}.
\end{proof}

For $m=1$ the algebra is the field generated by the normalized cross gains
of the component. At the half point a shared component fails exactly when
$D_i$ belongs to that field, since a nonzero column $(a,b)$ can then satisfy
$a+D_i b=0$. For separate components the only obstruction is $D_i=0$.
This recovers \cite[Theorem~5]{G}.

\newpage
\sect{Nilpotent chains and a two-antenna obstruction}\label{example}
Suppose the graph is connected and its algebra is $F[x]/(x^r)$ with $F$
acting by real scalars and $x$ acting as a nilpotent $J$ of index $r$.
The Jordan basis theorem over $F$ gives indecomposables
$T_k=F[x]/(x^k)$ for $1\le k\le r$. A map $T_k\to V$ may send $1$ to
any vector in $\ker J^k$. At the half point the complete test is therefore
$\sum_k k c_k=m/2$, $c_k\ge0$, and
\[
 \sum_{k=1}^r c_k\dim_F
 \{(a,b)\in T_k^2:(a(J)+D_i b(J))\ker J^k\subseteq U\}
 \le\dim_\R U .
\]
The expressions are independent of polynomial representatives on $\ker J^k$.
The real action can have several Jordan blocks of different sizes.

\begin{proposition}\label{gap}
Take three users, $m=2$, $J=e_{12}$ and every cross gain equal to $I$
except $g_{32}=-I+J$. Set
\[
 D_1=\operatorname{diag}(\sqrt2,1),\qquad D_2=D_3=\sqrt2 I .
\]
At the half point the inequalities $\rk([I\ \ D_i]E)\ge \rk(E)/2$ hold
for all idempotents over the component algebra in two arguments.
The module test fails and every achievable tuple satisfies
$d_1+d_2+d_3\le14/5$.
\end{proposition}
\begin{proof}
The unit edges form a spanning tree of the six-cycle. The algebra
$A=\Q[J]$ has $J^2=0$. Reduce $E\in M_2(A)$ modulo $J$. Ranks zero and
two force $E=0$ and $E=I$, respectively, since the ideal is square zero
(apply this to $I-E$ in the second case). In rank one, lift bases of the
image and kernel by applying $E$ and $I-E$ to lifts of the two vectors.
The resulting matrix is invertible over $A$, since its determinant has
nonzero constant term. Hence $\rk(E)=2$ over $\R$, and its image is
generated on $V$ by one column $(a,b)$ with rational constant terms
$a_0,b_0$ not both zero. The upper left entry of $a+D_i b$ is
$a_0+\sqrt2 b_0\ne0$, giving the required rank one lower bound.

At receiver one let $U=\R e_1$. All of $T_1^2$ maps into $U$ since
$\ker J=U$ and $D_1$ preserves $U$. On $T_2^2$ the only constraint is
$a_0+b_0=0$. Thus \eqref{mass} and \eqref{budget} require
\[
       c_1+2c_2=1,\qquad 2c_1+3c_2\le1 .
\]
The latter left side is at least $3/2$. The idempotent inequalities miss this
obstruction outside the semisimple case.

\topic{A uniform gap}
We prove the numerical bound directly from \eqref{formula}.
Write $A,B,C$ now for the independent inputs and $a,b,c$ for their second
coordinates. Divide entropies and mutual informations by $N>0$ for the
rest of the proof. Write $h_i$ for user $i$'s input entropy and put
\[
 u=H(B+C),\quad v=H(A+C),\quad w=H(A-B+JB),\quad t=H(a+b+c).
\]
\newpage
We first claim
\begin{equation}\label{first}
 H(a+c)+H(b)\le H(A+C+JB)\le v+(u-h_3)+(w-h_1).
\end{equation}
For the lower bound retain the second coordinate $a+c$ and condition
the first coordinate further on $A,C$. What remains random is $b$.
For the upper bound observe that $B+C$ and $A-B+JB$ are conditionally
independent given $B$. Their sum gives $A+C+JB$, so
\[
 \begin{aligned}
 H(A+C+JB)-v
 &= I(B;A+C+JB)\\
 &\le I(B;B+C,A-B+JB)\le u+w-h_3-h_1 .
 \end{aligned}
\]
Projection onto the second coordinate and \eqref{dp} give
\begin{equation}\label{next}
 t\le H(a+c)+u-h_3,\qquad t\le H(b)+u-h_2+v-h_3.
\end{equation}
For the first inequality add $b$ to $c$ with independent noise $a$.
For the second add $c$ to $b$, then add $a$ with $b$ as noise on $c$.
At receiver one the second coordinate of the total is $a+b+c$, so
$s_1+u\le1+t$. Adding \eqref{first} and \eqref{next} gives
\[
 2(s_1+u-1)\le 2t\le 3u+2v+w-h_1-h_2-3h_3 .
\]
Cancel $2u$, then use $h_i\ge s_i$ and $(u,v,w)\le(2-s_1,2-s_2,2-s_3)$
coordinatewise. This yields $4s_1+3s_2+4s_3\le10$. Add the pair bounds
for $(1,2)$ and $(2,3)$ to get $5(s_1+s_2+s_3)\le14$. The inequality
passes to the boxes and closure in \eqref{formula}.
\end{proof}

\topic{Scope and checks}
We do not claim sharpness of $14/5$. The script
\texttt{check/check.py} verifies the two dimensions and the linear combination
of inequalities in Proposition~\ref{gap} by exact arithmetic. The entropy
inequalities and general criterion have written proofs. The whole-region
test requires invertible direct links and excludes cross links of intermediate rank.

\topic{Provenance}
Developed and written with OpenAI Codex under Mack Grenfell's
direction. AI checks only. No human mathematical review or peer review.


\begin{thebibliography}{9}\small\setlength{\itemsep}{2pt}
\bibitem{G} M. Grenfell, \href{https://github.com/macklpgr/constant-interference/releases/tag/v1.0.0}{Degrees of freedom for every constant real Gaussian interference channel},
preprint, 2026, v1.0.0, Theorems~1 and~5.
\bibitem{Gul} R. G\"ul, D. Stotz, S.~A. Jafar, H. B\"olcskei and S. Shamai (Shitz),
Canonical conditions for $K/2$ degrees of freedom,
\href{https://arxiv.org/abs/2006.02310v1}{arXiv:2006.02310v1} (2020).
\bibitem{IQS} G. Ivanyos, Y. Qiao and K.~V. Subrahmanyam,
Non-commutative Edmonds' problem and matrix semi-invariants,
\href{https://arxiv.org/abs/1508.00690v2}{arXiv:1508.00690v2} (2016).
\bibitem{Krause} H. Krause, Abelian length categories of strongly unbounded type,
\href{https://arxiv.org/abs/1301.6665v1}{arXiv:1301.6665v1} (2013), Section~3.
\bibitem{SBV} D. Stotz and H. B\"olcskei,
\href{https://doi.org/10.1109/TIT.2016.2536666}{Degrees of freedom in vector interference channels},
\emph{IEEE Trans. Inform. Theory} \textbf{62} (2016), 4172--4197.
See also their \href{https://www.mins.ee.ethz.ch/research/downloads/dof_addendum.pdf}{addendum} (18 May 2016), \S III.E.
\bibitem{SBE} D. Stotz and H. B\"olcskei,
\href{https://doi.org/10.1109/TIT.2016.2593635}{Characterizing degrees of freedom through additive combinatorics},
\emph{IEEE Trans. Inform. Theory} \textbf{62} (2016), 6423--6435.
\bibitem{ZW} M. Zamanighomi and Z. Wang, Multiple-antenna interference network
with receive antenna joint processing and real interference alignment,
\href{https://arxiv.org/abs/1304.4567v2}{arXiv:1304.4567v2} (2014).
\end{thebibliography}
\end{document}